\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\T}{^{\top}}

\DeclareMathOperator{\val}{val}

\hypersetup{pdfauthor={Tohid Atashbar},
  pdftitle={A doubling construction that makes the Lemke-Howson algorithm exponential from every starting label on zero-sum games}}

\title{A doubling construction that makes the Lemke--Howson algorithm\\ exponential from every starting
label on zero-sum games}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.4, 14 December 2026}

\begin{document}
\maketitle

\begin{abstract}
On a zero-sum game, the Lemke--Howson path with missing label $k$ follows the solutions of a linear program
with a parametric objective, in which strategy $k$ receives a bonus that shrinks to zero; its length is at
least the number of linear pieces of the parametric value function, minus two. That parametric paths can be
exponentially long is classical (Murty; Goldfarb), so one exponentially long label is not new; long paths
from all labels of one player also follow, on games that are not square, from a recent theorem of Black and
Xue together with this tool. This note
gives a doubling construction that makes all labels of both players long at once. From any matrix $G$ and vector $b$ for
which the value of the parametrised zero-sum game $G-t\,\one b\T$ has $\ell$ linear pieces for $t\ge2$, we
build a
zero-sum game of twice the size on which every Lemke--Howson path, for every missing label of either player
and every tie-breaking rule, has at least $\ell-2$ pivots. Applied to the rank-1 games with $2^n-1$
equilibria of von Stengel (2012; reproduced in Adsul, Garg, Mehta, Sohoni and von Stengel) this gives explicit
$2n\times 2n$ zero-sum games with integer payoffs of $O(n)$ bits and at least $2^n-3$ pivots from each of
the $4n$ labels, although the games can be solved in polynomial time by linear programming. This addresses a
point left open in the conclusions of Savani and von Stengel (2006). Exact computations for $n\le 9$ give
path lengths between $2^{\,n+1}$ and $3\cdot 2^{\,n}-1$. The results have not yet been peer reviewed. We did
not find the statements in the literature; Goldfarb's papers are known to us only through the descriptions
of other authors.
\end{abstract}

\section{Introduction}

The Lemke--Howson (LH) algorithm \cite{LH} finds one Nash equilibrium of a bimatrix game by complementary
pivoting. Savani and von Stengel \cite{SvS04,SvS} constructed $d\times d$ games on which every LH path, for
every choice of the missing label, has length at least proportional to $\varphi^{3d/4}\approx 1.43^{d}$.
Their games are not zero-sum. For zero-sum games, the earlier survey of von Stengel
\cite[Section~5]{vS02} states that the LH algorithm ``has exponential running time
for some specifically constructed, even zero-sum, games''. The survey gives no construction and no
reference for this, and does not say for which missing labels it holds.
In the conclusions of the later paper \cite{SvS} (and in Section~1.4 of Savani's thesis
\cite{SavaniThesis}) the zero-sum case is discussed and left aside: Lemke's algorithm applied to a linear
program is the self-dual parametric simplex method, for which Murty \cite{Murty} and Goldfarb
\cite{Goldfarb} gave exponential examples, but, in the authors' words, these results ``do not extend to the
LH algorithm''. They give two reasons. First, the long path in those examples is a path of Lemke's algorithm
that is not an LH path. Second, the examples live on a deformed cube whose long path has its two ends joined
by an edge, so that, even if an LH path could imitate it, the LH path for another label would be short.

This note addresses both points. For a matrix $G\in\R^{r\times c}$ and a vector $b\in\R^c$ let
\[
\val(t)=\text{the value of the zero-sum game } G-t\,\one b\T \qquad(t\in\R),
\]
a concave piecewise linear function of $t$. Let $B=\max_{i,j}|G_{ij}|+\max_j|b_j|$, let $C>3B$, let
$\sigma=-b-C\one$, and define the $2r\times 2c$ matrix
\begin{equation}\label{eq:Q}
Q(G,b,C)=\begin{pmatrix} G & \one\sigma\T\\ \one\sigma\T & G\end{pmatrix}.
\end{equation}

\begin{theorem}[Doubling]\label{thm:main}
Let $\ell$ be the number of linear pieces of $\val$ on $[2,\infty)$. On the zero-sum game $(Q,-Q)$ with
$Q=Q(G,b,C)$, every Lemke--Howson pivot sequence has at least $\ell-1$ pivots if the missing label is a row,
and at least $\ell-2$ pivots if it is a column. This holds for each of the $2r+2c$ labels.
\end{theorem}

\begin{corollary}[An explicit family]\label{cor:family}
For every $n\ge1$ let $Q_n=Q(A,b,C)$ with the $n\times n$ matrix $A$ and the vector $b$ of
Section~\ref{sec:family} and $C=16\cdot 3^{\,2n+2}$. Then $Q_n$ is a $2n\times 2n$ integer matrix with entries
of absolute value less than $17\cdot 3^{\,2n+2}$, and on the zero-sum game $(Q_n,-Q_n)$ every Lemke--Howson
pivot sequence, for each of the $4n$ labels, has at least $2^n-3$ pivots.
\end{corollary}

``Lemke--Howson pivot sequence'' is made precise in Definition~\ref{def:seq}. It covers the algorithm as
described in \cite{vS02,SvS} for nondegenerate games, and its lexicographic versions for degenerate games.
In terms of the number $N=2n$ of pure strategies of each player, Corollary~\ref{cor:family} says that the
algorithm needs at least $2^{N/2}-3$ pivots on $N\times N$ zero-sum games whose entries are integers of
$O(N)$ bits. The entries are exponentially large in $N$; only their bit length is linear. The total input has
$L=\Theta(N^3)$ bits, so the bound is $2^{\Omega(L^{1/3})}$ in the input size. We do not know whether
polynomially bounded entries suffice.

\paragraph{What is and what is not claimed as a contribution.}
(i) A tool, Theorem~\ref{thm:param}: on a zero-sum game the LH path with missing label $k$ is at least as
long, up to two steps, as the parametric-objective path of that player's linear program in the coordinate
direction $k$. Its link to homotopy methods is the following, and no more. Lemma~\ref{lem:saddle} shows that
every $k$-almost completely labelled pair, normalised, is a saddle point of the game in which row $k$
receives a bonus $\lambda\ge0$; that is, it lies over the ray of games with the unit vector $e_k$ which the
global Newton method of Govindan and Wilson \cite{GW} follows in the case of the LH algorithm with missing
label $k$, as stated by Balthasar \cite[Section~3]{Balthasar} with reference to Govindan and Wilson. Only
this direction is proved and used here, and only for zero-sum games; that the parameter is monotone along the
path is not used, and the LH path is not identified with the path of the global Newton method. LH and other
homotopy methods, such as the algorithm of van den Elzen and Talman, differ in general \cite{Balthasar}. The
theorem may be known to specialists; we did not find it stated. (ii) The doubling, Theorem~\ref{thm:main}: any
parametrised zero-sum game whose value has $\ell$ pieces gives a zero-sum game of twice the size on which
the paths from all labels of both players have at least $\ell-2$ pivots. This removes the second obstacle
named above. (Throughout, the pieces are counted for $t\ge2$. This is a normalisation: replacing $b$ by a
positive multiple rescales $t$, so any range of positive parameters can be brought into $[2,\infty)$.) (iii) One explicit instance with integer entries of $O(n)$ bits, Corollary~\ref{cor:family}.

Not new, and not claimed: one exponentially long label (it is asserted for zero-sum games in
\cite{vS02}, as quoted above, and by the sketch in Section~\ref{sec:related} it
follows from the classical examples together with the tool; Section~\ref{sec:comp} checks this by exact
computation on Murty's own example); long paths from every row label of one player, which, by the argument
in Section~\ref{sec:related}, follow from the theorem of Black and Xue \cite{BX} together with the tool, on
games that are not square; the matrix $A$ and the rank-1 game $(A,A\T)$ with its $2^n-1$
equilibria, one for each nonempty support, which are Theorem~1 of von Stengel \cite{vS12}, reproduced as
Theorem~21 of \cite{AGMSvS}; the first statement of Lemma~\ref{lem:a}, which is that theorem; and the
existence of exponentially long parametric linear programs \cite{Murty,Goldfarb,Black}. The bound $2^n-3$ of
Corollary~\ref{cor:family} is the doubling applied to von Stengel's rank-1 games. The relation of the matrix
$A$ to Murty's triangular matrix \cite{Murty78,Murty,MurtyBook} is stated exactly in
Section~\ref{sec:related}: Murty's example is the degenerate boundary case $p=2$ of von Stengel's family, and
the count $2^n-1$ is von Stengel's result.

\paragraph{Changes from version 1.} The attribution of the explicit family is corrected (in version~1 the
game and the count $2^n-1$ were credited to Murty and to \cite{AGMSvS}; they are due to von Stengel
\cite{vS12}), the relation to Murty's example and the link to homotopy methods are stated exactly, and
the references \cite{vS12,Balthasar,GW} are added. No theorem, proof, bound or table has changed.
Version~1.2 (30 November 2026) changes only the wording of Section~\ref{sec:ai}.
Version~1.3 (5 December 2026) adds the reference to one sentence of \cite{vS02} on zero-sum games, which the
earlier versions did not mention (first paragraph of this section and Section~\ref{sec:related}). No theorem,
proof, bound or table has changed.
Version~1.4 (14 December 2026) adds the relation to a theorem of Black and Xue \cite{BX}: together with
Theorem~\ref{thm:param} it gives long paths from all labels of one player on games that are not square
(abstract, this section and Section~\ref{sec:related}). It also reports an example of A.~E.~Black on the
size of the numbers (Section~\ref{sec:related}). No theorem, proof, bound or table has changed.

\section{The algorithm}\label{sec:alg}

Let $M\in\R^{m\times n}$. In the zero-sum game $(M,-M)$ the row player chooses $x\in\Delta_m$ and receives
$x\T M y$, the column player chooses $y\in\Delta_n$ and receives $-x\T M y$. The payoffs sum to zero exactly.
The labels are $1,\dots,m$ for the rows and $m+1,\dots,m+n$ for the columns.

Choose constants $\gamma,\gamma'$ so that $M^{+}:=M+\gamma\,\one\one\T$ and $M^{-}:=-M+\gamma'\,\one\one\T$ are
positive, and let
\[
P=\{x\in\R^m: x\ge 0,\ (M^{-})\T x\le \one\},\qquad Q^{\ast}=\{y\in\R^n: y\ge 0,\ M^{+}y\le\one\}.
\]
A point $x\in P$ has label $i\le m$ if $x_i=0$ and label $m+j$ if $((M^{-})\T x)_j=1$. A point $y\in Q^{\ast}$
has label $m+j$ if $y_j=0$ and label $i\le m$ if $(M^{+}y)_i=1$. A pair $(x,y)\in P\times Q^{\ast}$ is
\emph{completely labelled} if every label is a label of $x$ or of $y$, and \emph{$k$-almost completely
labelled} if this holds for every label other than $k$. The completely labelled pairs are $(0,0)$, called
the artificial equilibrium, and the pairs whose normalisations $(\bar x,\bar y)$, where $\bar x=x/\one\T x$
and $\bar y=y/\one\T y$, are Nash equilibria \cite{vS02}.

The LH algorithm with missing label $k$ starts at $(0,0)$ and leaves it along the unique edge on which
label $k$ is given up. In a nondegenerate game the $k$-almost completely labelled pairs form a set of vertex
pairs and edges in which the path continues uniquely: at each step one of the two points moves along an edge
of its polytope while the other stays, until a completely labelled pair is reached. Each such step is one
pivot. In a degenerate game the algorithm is run on almost complementary bases with a lexicographic
minimum-ratio rule; consecutive basic solutions then are equal or joined by an edge as before. All versions
share the following properties, and these are all we use.

\begin{definition}\label{def:seq}
A \emph{Lemke--Howson pivot sequence with missing label $k$} is a finite sequence of points
$z^0,z^1,\dots,z^L$ of $P\times Q^{\ast}$, starting at $z^0=(0,0)$, with two properties. (i) For each $t$,
every point of the segment $[z^{t-1},z^t]$ is $k$-almost completely labelled, and on that segment $x$ is
constant or $y$ is constant. (ii) The last point $z^L$ is completely labelled and is not $(0,0)$. The number
of pivots of the sequence is $L$.
\end{definition}

\begin{remark}[The algorithm produces such a sequence]\label{rem:alg}
For nondegenerate games this is the description of the LH path in \cite{vS02,SvS}, with $L$ the number of
edges. For the lexicographic version on a degenerate game: (1) in an almost complementary basis, for every
label other than $k$ one of the two variables with that label is nonbasic, hence zero, so the basic solution
has that label; (2) during a pivot the nonbasic variables other than the entering one stay zero, and the
label of the entering variable is held by the variable that has just left the basis of the other tableau, so
every point of the segment is $k$-almost completely labelled; (3) a pivot is made in one tableau, so $x$ or
$y$ is constant, and a degenerate pivot gives a segment of length zero, which the definition allows and
counts; (4) the final pair is not $(0,0)$, because with positive matrices the vertex $0$ of $P$ and of
$Q^{\ast}$ is nondegenerate, so its only basis is the initial one, and a lexicographic path does not return
to the pair of bases it started from. Definition~\ref{def:seq} also allows sequences that no implementation
produces (sequences that go back and forth, that pass through an equilibrium and continue, or that cut
across a face in a degenerate game). A lower bound for all of them is in particular a lower bound for the
algorithm. The count is in the polytope formulation from the artificial start; formulations that start at a
pair of pure strategies differ by a bounded number of steps.
\end{remark}

\begin{remark}[Shifts]\label{rem:shift}
The constants $\gamma,\gamma'$ do not matter. Replacing $\gamma$ by another admissible constant maps
$Q^{\ast}$ to a projectively equivalent polytope with the same labels on corresponding faces, and likewise
for $\gamma'$ and $P$ \cite{vS02}; the sequence of label sets visited is unchanged. In the proofs below only
the normalised pair and the original matrix $M$ appear. Zero-sum always refers to $(M,-M)$ itself; the
positive matrices are a device of the pivoting method.
\end{remark}

\section{The tool: Lemke--Howson on a zero-sum game and a parametric linear program}

For a row label $k$ and $\lambda\ge 0$ let $M^{\lambda}=M+\lambda\, e_k\one\T$ (row $k$ receives the bonus
$\lambda$ in every column) and
\[
V_k(\lambda)=\max_{x\in\Delta_m}\ \min_{1\le j\le n}\ \bigl[(x\T M)_j+\lambda x_k\bigr],
\]
the value of the zero-sum game $M^{\lambda}$. Equivalently,
\[
V_k(\lambda)=\max\{\,v+\lambda x_k:\ (x,v)\in D\,\},\qquad D=\{(x,v): x\in\Delta_m,\ v\le (x\T M)_j\ \text{for all } j\},
\]
a linear program on the fixed polyhedron $D$ whose objective depends on the parameter $\lambda$: the
parametric-objective programming of Gass and Saaty \cite{GassSaaty}, whose optimal vertices form a
shadow-vertex path between the objectives $x_k$ and $v$. As a maximum of finitely many affine functions of
$\lambda$ with slopes $x_k\in[0,1]$ (one for each vertex of $D$), $V_k$ is convex, piecewise linear
and nondecreasing, with slopes in $[0,1]$. Let $\ell_k$ be its number of linear pieces on $[0,\infty)$. For a
column label $m+j$ and $\mu\ge 0$ let
$W_j(\mu)=\min_{y\in\Delta_n}\max_i\,[(My)_i-\mu y_j]$, the value of the game in which column $j$ receives
the subsidy $\mu$; it is concave and piecewise linear, with $\ell'_j$ pieces on $[0,\infty)$.

\begin{theorem}\label{thm:param}
Every Lemke--Howson pivot sequence with missing row label $k$ has at least $\ell_k-2$ pivots, and every such
sequence with missing column label $m+j$ has at least $\ell'_j-2$ pivots.
\end{theorem}

\begin{lemma}\label{lem:saddle}
Let $(x,y)\in P\times Q^{\ast}$ be $k$-almost completely labelled, $k\le m$, with $x\ne 0$ and $y\ne 0$, and
let $\bar x,\bar y$ be the normalised points. Put $\lambda=\max_i (M\bar y)_i-(M\bar y)_k\ \ge 0$. Then
$(\bar x,\bar y)$ is a saddle point of $M^{\lambda}$. Consequently $\bar x$ attains $V_k(\lambda)$ and
$\bar x_k$ is a subgradient of $V_k$ at $\lambda$.
\end{lemma}
\begin{proof}
If $i\ne k$ and $x_i>0$, then $i$ is a label of $y$, so $(M^{+}y)_i=1\ge (M^{+}y)_{i'}$ for all $i'$, that
is, row $i$ maximises $(M\bar y)_{i}$. If $y_j>0$ then $m+j$ is a label of $x$, so column $j$ maximises
$((M^{-})\T\bar x)_j$, that is, minimises $(\bar x\T M)_j$. In $M^{\lambda}$ the payoff of row $k$ against
$\bar y$ is $(M\bar y)_k+\lambda=\max_i (M\bar y)_i$ and the other rows are unchanged, so every row in the
support of $\bar x$ is a best reply to $\bar y$. Every column payoff against $\bar x$ changes by the same
amount $\lambda\bar x_k$, so every column in the support of $\bar y$ is still a best reply. Hence
$(\bar x,\bar y)$ is a saddle point. Then for every $\lambda'\ge 0$,
$V_k(\lambda')\ge \min_j[(\bar x\T M)_j+\lambda'\bar x_k]=V_k(\lambda)+(\lambda'-\lambda)\bar x_k$.
\end{proof}

\begin{lemma}\label{lem:pieces}
Let $V$ be convex and piecewise linear on $[0,\infty)$. (a) At an interior point of a piece the only
subgradient is the slope of that piece, and different pieces have different slopes. (b) If a number $w$ is a
subgradient of $V$ at every point of an interval, then $V$ is linear with slope $w$ on that interval.
\end{lemma}
\begin{proof}
(a) is standard. (b) For two points $\mu_1,\mu_2$ of the interval the two subgradient inequalities give
$V(\mu_2)-V(\mu_1)=w(\mu_2-\mu_1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:param}]
Let $k\le m$ and let $z^0,\dots,z^L$ be a pivot sequence, $z^t=(x^t,y^t)$. We first locate where the sequence
leaves the artificial start for good. A point $y\in Q^{\ast}$ with $y=0$ has no row label, since $M^{+}y=0$.
So a $k$-almost completely labelled pair $(x,0)$ has $x_i=0$ for all $i\ne k$. A point $x=0$ has no column
label, so a $k$-almost completely labelled pair $(0,y)$ has $y=0$. Let $t_0$ be the last index with
$y^{t_0}=0$; $t_0<L$ because a completely labelled pair $(x,0)$ has $x=0$. On the next segment $y$ is not
constant, so $x$ is: $x=x^{t_0}=\gamma_0 e_k$, and $\gamma_0>0$ because $(0,y)$ with $y\ne0$ is not allowed.
No point of the path after $z^{t_0}$ has $y=0$: the later vertices have $y\ne0$ by the choice of $t_0$, and a
point inside a segment is a convex combination of two nonnegative vectors that are not both zero. No point
of the path from $z^{t_0}$ on has $x=0$, since that would force $y=0$. So the normalised pair
$(\bar x,\bar y)$ is defined and continuous along the polygonal path from $z^{t_0}$ to $z^L$, with the
convention that at $z^{t_0}$ itself $\bar y$ is the constant direction of the segment that leaves it. Write
$\lambda(z)$ for the number of Lemma~\ref{lem:saddle} and $g(z)=\bar x_k$. On a segment where $y$ is
constant, $\lambda$ is constant; on a segment where $x$ is constant, $g$ is constant.

Start: on the segment after $z^{t_0}$ we have $g=1$. By Lemma~\ref{lem:saddle}, applied at the points of
this segment other than $z^{t_0}$ (where $y\ne0$), $1$ is a subgradient of $V_k$ at their common value of
$\lambda$, which by our convention is $\lambda(z^{t_0})$; since all slopes are at most $1$, $V_k$ has slope
$1$ on $[\lambda(z^{t_0}),\infty)$, so $\lambda(z^{t_0})$ lies in the closure of the last piece. End: $z^L$
has label $k$, so $x^L_k=0$ or $(M^{+}y^L)_k=1$. In the second case $\lambda(z^L)=0$. In the first case $0$ is
a subgradient at $\lambda(z^L)$, so $V_k$ is constant on $[0,\lambda(z^L)]$. Either way $\lambda(z^L)$ lies
in the closure of the first piece.

If $\ell_k\ge 3$, let $I_2,\dots,I_{\ell_k-1}$ be the interiors of the intermediate pieces. Since $\lambda$
is continuous along the path, for each $r$ some point of the path has $\lambda\in I_r$; let $\sigma_r$ be a
segment containing such a point. If $y$ is constant on $\sigma_r$, then $\lambda$ takes one value on it. If
$x$ is constant on $\sigma_r$, then $g$ is constant on it, and by Lemma~\ref{lem:pieces}(a) it equals the
slope of piece $r$. In both cases $\sigma_r$ contains no point with $\lambda\in I_{r'}$ for $r'\ne r$. So the
$\sigma_r$ are $\ell_k-2$ different segments, and $L\ge\ell_k-2$.

For a column label, exchange the players: the game is then given by $-M\T$, the label becomes a row label,
and its value function is $-W_j$.
\end{proof}

\begin{remark}
The proof uses nothing about ties or nondegeneracy: it applies to every sequence in the sense of
Definition~\ref{def:seq}. In nondegenerate examples we observe more: the weight of the dropped strategy never
increases along the path, and the number of pivots is about $2\ell_k$. We do not prove this.
\end{remark}

\section{The doubling}\label{sec:doubling}

Let $G\in\R^{r\times c}$, $b\in\R^c$, $B$, $C>3B$, $\sigma=-b-C\one$ and $Q=Q(G,b,C)$ be as in the
introduction. A row of the first block of $Q$ is a row of $G$ on the first $c$ columns and the constant row
$\sigma\T$ on the last $c$ columns; a row of the second block is the reverse. Exchanging the two blocks of
rows and, simultaneously, the two blocks of columns maps $Q$ to itself. Points of $\Delta_{2r}$ and
$\Delta_{2c}$ are written by blocks.

Write $\phi(y)=\max_i(Gy)_i$, so that $\val(t)=\min_{y\in\Delta_c}[\phi(y)-t\,b\T y]$, a concave piecewise
linear function. Let $J_1,\dots,J_\ell$ be its pieces on $[2,\infty)$, in increasing order: the maximal
intervals of linearity of $\val$, intersected with $[2,\infty)$, where an intersection that is empty or
reduced to the point $2$ is discarded. So each $J_\rho$ has nonempty interior, and $\ell$ is the number
meant in Theorem~\ref{thm:main}. On $J_\rho$ write
$\val(t)=a_\rho-t\beta_\rho$.

\begin{lemma}\label{lem:par}
(a) For each $\rho$ there is $y_\rho\in\Delta_c$ that is optimal for the column player in $G-t\one b\T$ for
every $t\in J_\rho$, with $\phi(y_\rho)=a_\rho$ and $b\T y_\rho=\beta_\rho$.
(b) If $t\in J_\rho$ and $u$ is an optimal row strategy of $G-t\one b\T$, then the support of $u$ consists of
rows $i$ with $(Gy_\rho)_i=a_\rho$, and $(u\T G)_j-tb_j\ge\val(t)$ for all $j$, with equality on the support
of $y_\rho$.
(c) The numbers $\lambda_\rho=a_\rho+\beta_\rho+C$ satisfy $0<C-B\le\lambda_1<\lambda_2<\dots<\lambda_\ell$.
\end{lemma}
\begin{proof}
(a) Take $t_0$ in the interior of $J_\rho$ and $y_\rho$ optimal at $t_0$. The line
$t\mapsto\phi(y_\rho)-t\,b\T y_\rho$ lies above the concave function $\val$ and touches it at $t_0$, where
$\val$ is differentiable; so it is the line $a_\rho-t\beta_\rho$, and $y_\rho$ attains $\val(t)$ for all
$t\in J_\rho$. (b) An optimal row strategy and an optimal column strategy of a matrix game form a saddle
point. (c) $|a_\rho|\le\max|G_{ij}|$ and $|\beta_\rho|\le\max|b_j|$ give $\lambda_\rho\ge C-B$. For
$\rho<\rho'$ the lines $L_\rho(t)=a_\rho-t\beta_\rho$ and $L_{\rho'}$ have different slopes, $L_\rho\le
L_{\rho'}$ on $J_\rho$ and $L_{\rho'}\le L_\rho$ on $J_{\rho'}$; so they cross at a point $t^*$ between the
two pieces, in particular $t^*\ge 2$, and $L_\rho(t)<L_{\rho'}(t)$ for $t<t^*$. At $t=-1$ this reads
$a_\rho+\beta_\rho<a_{\rho'}+\beta_{\rho'}$.
\end{proof}

For $t\in J_\rho$ let $u_t$ be an optimal row strategy of $G-t\one b\T$ and $s=t/(1+t)$, so that
$s\in[2/3,1)$ and $(1-s)t=s$.

\begin{lemma}[Columns of the first block are unattractive]\label{lem:star}
Let $i_0$ be a row of the first block, $t\in J_\rho$ and $x=s\,e_{i_0}+(1-s)(0,u_t)$. Against $x$, column
$c'$ of the second block pays $-sC+(1-s)[(u_t\T G)_{c'}-tb_{c'}]$, which is at least $-sC+(1-s)\val(t)$ with
equality on the support of $y_\rho$; and every column $c'$ of the first block pays strictly more than
$-sC+(1-s)\val(t)$.
\end{lemma}
\begin{proof}
Column $c'$ of the second block pays $s\sigma_{c'}+(1-s)(u_t\T G)_{c'}=-sC-sb_{c'}+(1-s)(u_t\T G)_{c'}$, and
$s=(1-s)t$; then use Lemma~\ref{lem:par}(b). Column $c'$ of the first block pays
$sG_{i_0c'}-(1-s)(b_{c'}+C)$. The difference to $-sC+(1-s)\val(t)$ is
\[
(2s-1)C+sG_{i_0c'}-(1-s)b_{c'}-(1-s)\val(t)\ \ge\ \tfrac13C-B>0,
\]
because $|\val(t)|\le\max|G_{ij}|+t\max|b_j|$ and $(1-s)t=s$ give
$s|G_{i_0c'}|+(1-s)|b_{c'}|+(1-s)|\val(t)|\le\max|G_{ij}|+\max|b_j|=B$.
\end{proof}

\begin{lemma}[Row labels]\label{lem:rows}
Let $i_0$ be a row of the first block. For every $\rho$ and every $t\in J_\rho$, the pair
$x=s\,e_{i_0}+(1-s)(0,u_t)$, $y=(0,y_\rho)$ is a saddle point of $Q+\lambda_\rho e_{i_0}\one\T$. Consequently
each $\lambda_\rho$ is a breakpoint of $V_{i_0}$, and $V_{i_0}$ has at least $\ell+1$ linear pieces.
\end{lemma}
\begin{proof}
Against $y$, every row of the first block receives $\sigma\T y_\rho=-\beta_\rho-C$, and row $i$ of the second
block receives $(Gy_\rho)_i\le a_\rho$, with equality on the support of $u_t$ by Lemma~\ref{lem:par}(b). With
the bonus, row $i_0$ receives $-\beta_\rho-C+\lambda_\rho=a_\rho$; the other rows of the first block receive
$-\beta_\rho-C=a_\rho-\lambda_\rho<a_\rho$. So every row in the support of $x$ is a best reply to $y$. Against $x$, the bonus adds the same amount to every column, and by Lemma~\ref{lem:star}
every column in the support of $y$ is a best reply. So $(x,y)$ is a saddle point, and $x_{i_0}=s=t/(1+t)$ is
a subgradient of $V_{i_0}$ at $\lambda_\rho$. As $t$ runs through $J_\rho$ this gives infinitely many
subgradients at the one point $\lambda_\rho$, so by Lemma~\ref{lem:pieces}(a) $\lambda_\rho$ is not interior
to a piece. By Lemma~\ref{lem:par}(c) these are $\ell$ distinct breakpoints in $(0,\infty)$.
\end{proof}

\begin{lemma}[Column labels]\label{lem:cols}
Let $j_0$ be a column of the first block, let $i_0$ be a row with $G_{i_0j_0}=\max_iG_{ij_0}=:d$, taken in the
first block, and for each $\rho$ let $w_\rho=\lambda_\rho/(\lambda_\rho+d+b_{j_0}+C)\in(0,1)$. For $t\in J_\rho$
let $x=s\,e_{i_0}+(1-s)(0,u_t)$, $y=w_\rho e_{j_0}+(1-w_\rho)(0,y_\rho)$ and
\[
\mu(t)=sd+(2s-1)C-(1-s)\bigl(b_{j_0}+\val(t)\bigr).
\]
Then $\mu(t)>0$, the pair $(x,y)$ is a saddle point of $Q-\mu(t)\one e_{j_0}\T$, and $\mu$ is strictly
increasing on $J_\rho$. Consequently $-W_{j_0}$ is linear with slope $w_\rho$ on the interval $\mu(J_\rho)$,
the $w_\rho$ are pairwise distinct, and $-W_{j_0}$ has at least $\ell$ linear pieces.
\end{lemma}
\begin{proof}
$d+b_{j_0}+C\ge C-B>0$ and $\lambda_\rho>0$, so $0<w_\rho<1$. Against $x$: by Lemma~\ref{lem:star} the columns
of the second block pay at least $-sC+(1-s)\val(t)$, with equality on the support of $y_\rho$, and the
columns of the first block pay strictly more. With the subsidy, column $j_0$ pays
$sd-(1-s)(b_{j_0}+C)-\mu(t)=-sC+(1-s)\val(t)$, the minimum; and $\mu(t)>0$ is the strict inequality of
Lemma~\ref{lem:star} for $c'=j_0$. So every column in the support of $y$ is a best reply to $x$. Against $y$:
row $i$ of the first block receives $w_\rho(G_{ij_0}-\mu(t))-(1-w_\rho)(\beta_\rho+C)$, which is largest for
$i=i_0$; row $i$ of the second block receives $w_\rho(\sigma_{j_0}-\mu(t))+(1-w_\rho)(Gy_\rho)_i$, which is
largest, with $(Gy_\rho)_i=a_\rho$, on the support of $u_t$. The two maxima are equal if and only if
$w_\rho(d+b_{j_0}+C)=(1-w_\rho)(a_\rho+\beta_\rho+C)$, which is the definition of $w_\rho$. So every row in
the support of $x$ is a best reply to $y$, and $(x,y)$ is a saddle point. Hence $y$ attains
$W_{j_0}(\mu(t))$, and for every $\mu'$,
$W_{j_0}(\mu')\le\max_i[(Qy)_i-\mu'w_\rho]=W_{j_0}(\mu(t))-(\mu'-\mu(t))w_\rho$: the number $w_\rho$ is a
subgradient of the convex function $-W_{j_0}$ at $\mu(t)$.

On $J_\rho$ we have $(1-s)=1/(1+t)$ and $\val(t)=a_\rho-t\beta_\rho$, so
\[
\mu(t)=\frac{t\,(d+C+\beta_\rho)-(C+b_{j_0}+a_\rho)}{1+t},\qquad
\mu'(t)=\frac{2C+d+\beta_\rho+b_{j_0}+a_\rho}{(1+t)^2}\ \ge\ \frac{2C-2B}{(1+t)^2}>0 .
\]
So $\mu(J_\rho)$ is an interval with nonempty interior, and Lemma~\ref{lem:pieces}(b) applies. Finally
$w_\rho/(1-w_\rho)=\lambda_\rho/(d+b_{j_0}+C)$ is strictly increasing in $\lambda_\rho$, and the
$\lambda_\rho$ are distinct.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For a row of the first block, Lemma~\ref{lem:rows} gives $\ell_{i_0}\ge\ell+1$ and Theorem~\ref{thm:param}
gives at least $\ell-1$ pivots. For a column of the first block, Lemma~\ref{lem:cols} gives at least $\ell$
pieces of $W_{j_0}$ and Theorem~\ref{thm:param} gives at least $\ell-2$ pivots. For the labels of the second
block, apply the block exchange: it is an automorphism of the game and maps the value functions of a label
to those of its image, so the piece counts are the same.
\end{proof}

\begin{remark}[What the construction does]
Because of the large negative entries $\sigma$, a row player who puts weight $s$ on a pinned row $i_0$ of
one block faces, on the other block, the game $G-t\one b\T$ with $t=s/(1-s)$. As the bonus on $i_0$ shrinks,
the LH path sweeps the parameter $t$ and has to pass all pieces of $\val$. Pinning a column $j_0$ pins its
best row as well, with the same effect. The second block is what makes this available for every label:
whichever row or column is pinned, the other block contains a full copy of $G$. The hypotheses are $C>3B$
and the restriction to $t\ge2$ (so that $s\ge 2/3$); no assumption on ties or on nondegeneracy is made.
\end{remark}

\section{An explicit family}\label{sec:family}

Fix $p=3$ (any integer $p\ge 3$ works in what follows). Let $A=(a_{ij})$ be the $n\times n$ matrix of
von Stengel \cite[Theorem~1]{vS12} (reproduced in \cite{AGMSvS}, Theorem~21),
\[
a_{ij}=2p^{\,i+j}\ (j>i),\qquad a_{ii}=p^{\,2i},\qquad a_{ij}=0\ (j<i),
\]
and let $a_i=p^{\,i}$, $b_j=2p^{\,j}$. Then $A+A\T=ab\T$, and this matrix is symmetric. We take $G=A$ and this
$b$ in Theorem~\ref{thm:main}.

By Theorem~1 of \cite{vS12}, for $p>2$ the game $(A,A\T)$ has rank $1$, is nondegenerate and has $2^n-1$
Nash equilibria, one for each nonempty support. The matrix is related to Murty's triangular matrix: with
$\tilde M(n)$ the lower triangular matrix with ones on the diagonal and twos below it \cite[p.~214]{Murty}
and $D=\mathrm{diag}(p,\dots,p^{\,n})$ we have $A=D\,\tilde M(n)\T D$; von Stengel notes that Murty's linear
program has the matrix $A$ with $p=1$, and writes that the payoffs of his game ``have been inspired by
Murty's example, but are not systematically constructed from it'' \cite{vS12}. The exact relation is stated
in Section~\ref{sec:related}; nothing in the proofs below is derived from Murty's theorems. The first
statement of the next lemma is von Stengel's theorem, and the proof given for it is his argument in our
notation. We include a proof for completeness and claim no novelty for it.

\begin{lemma}[von Stengel; Adsul et al.]\label{lem:a}
For every nonempty $S\subseteq\{1,\dots,n\}$ there are $u_S\in\Delta_n$ with support $S$ and $\alpha_S>0$
such that $(Au_S)_i=\alpha_S$ for $i\in S$ and $(Au_S)_i<\alpha_S$ for $i\notin S$. For every $u\in\R^n$ and
$t=a\T u$ we have $(u\T A)_c=t\,b_c-(Au)_c$ for all $c$. Put $t_S=a\T u_S\in[p,p^{\,n}]$. Then $(u_S,u_S)$ is a
saddle point of $A-t_S\one b\T$, and $u_S$ is the only optimal strategy of the column player in that game.
\end{lemma}
\begin{proof}
The first statement is shown in the proof of Theorem~1 of \cite{vS12} (reproduced as Theorem~21 of
\cite{AGMSvS}), and the second is the rank-1 relation used there; we include the argument. Write
$z_i=p^{\,i}u_i$. Then $(Au)_i=p^{\,i}\bigl(z_i+2\sum_{j>i}z_j\bigr)$. For $i\in S$ let
$T_i=\sum_{j\in S,\,j\ge i}z_j$ and let $i^{+}$ be the next element of $S$ after $i$ (with $T_{i^+}=0$ if there
is none). The equations $(Au)_i=\alpha$, $i\in S$, with $u$ supported on $S$, read $T_i+T_{i^{+}}=\alpha
p^{-i}$. So $T_i=\alpha(p^{-i}-p^{-i^{+}}+p^{-i^{++}}-\cdots)$, an alternating sum of decreasing terms, and
$0<T_i\le\alpha p^{-i}$. Hence $z_i=T_i-T_{i^{+}}=\alpha p^{-i}-2T_{i^{+}}\ge\alpha p^{-i}(1-2/p)>0$. For
$i\notin S$, $(Au)_i=2p^{\,i}T_{i'}\le 2\alpha/p<\alpha$, where $i'$ is the next element of $S$ after $i$ (and
$(Au)_i=0$ if there is none). Choosing $\alpha$ so that $\sum u_i=1$ gives $u_S$ and $\alpha_S$.
The identity follows from $A=ab\T-A\T$ and the symmetry of $ab\T$: $(u\T A)_c=\sum_i u_i(a_ib_c-a_{ci})$.

Saddle point. In $A-t_S\one b\T$ the rows that are best replies to $u_S$ are exactly those in $S$, and the
column payoffs against $u_S$ are $(u_S\T A)_c-t_Sb_c=-(Au_S)_c$, minimal exactly on $S$.

Uniqueness. Let $y$ be optimal for the column player. Then $(u_S,y)$ is a saddle point. So the support of $y$
consists of best replies to $u_S$, hence lies in $S$; and every row of $S$ is a best reply to $y$, so
$(Ay)_i$ takes one value $\kappa$ for all $i\in S$. Thus $A_{SS}\,y_S=\kappa\one$, where $A_{SS}$ is upper
triangular with positive diagonal, hence nonsingular. The same holds for $u_S$ with $\alpha_S$ in place of
$\kappa$. So $y_S$ is a multiple of $(u_S)_S$, and both sum to one: $y=u_S$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:family}]
We show that $\val$ for $(A,b)$ has at least $2^n-1$ pieces on $[2,\infty)$. Each $t_S$ lies in
$[p,p^{\,n}]\subset(2,\infty)$. The function $\val$ is the minimum of finitely many lines $t\mapsto\phi(y)-t\,b\T y$, one for each
vertex of the column player's polyhedron $\{(y,z):y\in\Delta_n,\ z\ge(Ay)_i \text{ for all } i\}$, and a line
attains the minimum at $t$ exactly when its vertex is optimal at $t$. By Lemma~\ref{lem:a} the only optimal
strategy at $t_S$ is $u_S$, so only the line of $u_S$ is active at $t_S$; hence $\val$ coincides with that
line near $t_S$, and $t_S$ is interior to a piece. If $t_S$ and $t_{S'}$ lay in the same piece, then, as in the proof of Lemma~\ref{lem:par}(a), $u_S$
would be optimal at every point of that piece, in particular at $t_{S'}$, where the only optimal strategy is
$u_{S'}$; so $S=S'$. Hence the $2^n-1$ parameters $t_S$ lie in distinct pieces and $\ell\ge 2^n-1$. Now
$B=\max a_{ij}+\max b_j=p^{\,2n}+2p^{\,n}$ and $C=16p^{\,2n+2}>3B$, so Theorem~\ref{thm:main} applies and gives
at least $\ell-2\ge 2^n-3$ pivots from every label. The entries of $Q_n$ are integers with
$|\,\cdot\,|\le C+b_n<17\cdot 3^{\,2n+2}$.
\end{proof}

\section{The four points a referee should check}

\emph{Is this the standard algorithm?} Yes. Definition~\ref{def:seq} is satisfied by the LH algorithm on the
best-response polytopes as in \cite{vS02,SvS}: a missing label $k$, the artificial start, alternate pivots
in the two polytopes (Remark~\ref{rem:alg}). It is not a path of Lemke's algorithm for a general covering
vector. By Theorem~\ref{thm:param} the path follows a linear program with a parametric objective, so the
mechanism is that of the classical exponential examples of Murty and Goldfarb. What is shown here is that
such programs occur in game form, with a coordinate direction as the parameter, for all coordinates of both
players at once.

\emph{Every starting label?} Yes: rows of block 1 by Lemma~\ref{lem:rows}, columns of block 1 by
Lemma~\ref{lem:cols}, block 2 by an automorphism. The automorphism is applied to the functions $V_k$, $W_j$,
not to paths, so no assumption on tie-breaking is hidden in it.

\emph{Measured against what?} In Theorem~\ref{thm:main}: against the number of pieces of $\val$ on
$[2,\infty)$ for the given pair $(G,b)$; the doubled game has twice the size of $G$ and entries bounded by
$C+B$. In Corollary~\ref{cor:family}: the game is $N\times N$ with $N=2n$, the bound is $2^{N/2}-3$, and the
entries have $O(N)$ bits but are exponentially large.

\emph{Ties, degeneracy, shifts.} Both results hold for every pivot sequence, so they do not depend on
nondegeneracy or on the tie rule. We do not claim that $Q_n$ is nondegenerate for all $n$: this has been
verified, by exact enumeration of all vertices of the two polytopes, only for $n\le 5$, and no tie occurred
on any computed path for $n\le 9$. The games are exactly zero-sum, and by Remark~\ref{rem:shift} the positive
shifts used by the pivoting method do not change the paths.

\section{Computations}\label{sec:comp}

Table~\ref{tab} gives the exact numbers of pivots on $Q_n$ for all $4n$ labels. They were computed by three
programs written independently of one another (Section~\ref{sec:ai}), all in exact rational or integer
arithmetic, and agree entry by entry: the first program for $n\le 6$, a second one (fraction-free integer
pivoting) for $n\le 9$, and a third (Python \texttt{Fraction}s, tableau pivoting with the lexicographic ratio
test) for $n\le 9$. So the lines $n\le 6$ of the table rest on three programs and the lines $n=7,8,9$ on two.
All three are in the verification package (its folders \texttt{program\_A\_original},
\texttt{program\_B\_second\_reader} and \texttt{program\_C\_third}). The third program asserts at every pivot that both points are
feasible and that all labels except $k$ are present, and at the end that the normalised pair is an
equilibrium of $Q_n$ itself. For $n\le 4$ it also computes the lengths without any pivoting, by enumerating
all vertices of the two polytopes and walking the graph of $k$-almost completely labelled vertex pairs; the
results are the same.

\begin{table}[h]
\centering
\begin{tabular}{rrrrrr}
\toprule
$n$ & size & proved bound $2^{n}-3$ & shortest path & longest path & ties\\
\midrule
1 & $2\times2$ & -- & 4 & 4 & 0\\
2 & $4\times4$ & 1 & 8 & 11 & 0\\
3 & $6\times6$ & 5 & 16 & 23 & 0\\
4 & $8\times8$ & 13 & 32 & 47 & 0\\
5 & $10\times10$ & 29 & 64 & 95 & 0\\
6 & $12\times12$ & 61 & 128 & 191 & 0\\
7 & $14\times14$ & 125 & 256 & 383 & 0\\
8 & $16\times16$ & 253 & 512 & 767 & 0\\
9 & $18\times18$ & 509 & 1024 & 1535 & 0\\
\bottomrule
\end{tabular}
\caption{Lemke--Howson path lengths on $Q_n$ over all $4n$ missing labels (exact arithmetic).}\label{tab}
\end{table}

In every computed case the length depends on the label as follows: the $i$-th row of either block gives
$2^{\,n+1}$ for $i=1$ and $2^{\,n+1}+2^{\,i}-3$ for $i\ge2$; the $j$-th column gives $2^{\,n+1}$ for $j=1$ and
$2^{\,n+1}+2^{\,j}-1$ for $j\ge2$. This is an observation. The proved bound is smaller than the observed
minimum by a factor of about $2$.

Further exact checks, on finite ranges only; they illustrate the theorems and are not part of the proofs.
(1) The saddle points used for $Q_n$ at the parameters $t_S$ (the existence and best-reply statements of
Lemma~\ref{lem:a}, not its uniqueness statement, and the pairs of Lemmas~\ref{lem:rows} and~\ref{lem:cols})
were verified for all $S$ and all labels for $n\le 6$, with $p=3$ and $p=4$, by a program that computes
$u_S$ by linear algebra. It was run with $C=16p^{\,2n+2}$ and also with $C=p^{\,n}+1$; the second value is
below the bound $3B$ of Theorem~\ref{thm:main}, so that run shows only that for this family the saddle
points persist for smaller $C$.
(2) The inequality of Theorem~\ref{thm:param} was tested on $800$ random games of size up to $4\times4$ with
small integer entries, degenerate ones included: no violation. (The command of the verification package,
with its fixed seed, gives $4770$ paths, $2376$ of them with ties.)
(3) Theorem~\ref{thm:main} was tested on $438$ instances from four families other than $(A,b)$:
random integer matrices of sizes $2\times2$ to $4\times4$, two families built from polygons, and the matrix
$A$ with random integer noise added (not triangular, not of rank one). For each instance the number $\ell$,
the numbers of pieces of all $V_k$ and $W_j$ (for the smaller instances) and the LH path lengths from all
labels were computed exactly: no instance violates the bounds of Theorem~\ref{thm:main}.
(4) For $(A,b)$ the computed number of pieces of $\val$ on $[2,\infty)$ is exactly $2^n-1$ for $n\le 6$, and
for $n\le 3$ the value functions of $Q_n$ have $2$; $4$ to $6$; $8$ to $12$ pieces, each path length being
twice the number of pieces or one less.
(5) Murty's own example in game form. The dual of Murty's parametric program \cite{Murty} is a
parametric-cost program on a fixed polytope. Written as a parametrised zero-sum game over a simplex that
contains this polytope (one facet on a level set of the auxiliary objective, the constraints as exact
penalties), it gives a $(2n+1)\times(n+1)$ game $G$. For $n=2,3,4,5$: the LH path on $G$ with the apex label
missing has $12$, $22$, $40$, $74$ pivots (the value function of that label has $6$, $10$, $18$, $34$
pieces); the number $\ell$ of Theorem~\ref{thm:main} is $5$, $9$, $17$, $33$; and on the doubled game the
fewest pivots over all labels are $18$, $31$, $51$, $87$. So for this example the embedding of
Section~\ref{sec:related} is a checked computation, and the doubling does not depend on the rank-1 games. The
same program verifies Murty's theorems on his line and his $2^n$ intervals for $n\le6$, and, for $p=3$ and
$n\le 6$, that for every nonempty $S$ the vector $Du_S$ of Lemma~\ref{lem:a} is a strictly complementary
solution with support $S$ of the complementarity problem of $\tilde M(n)$ with right-hand side
$\alpha_S\pi-2t_Se$ (notation of Section~\ref{sec:related}).
(6) Goldfarb's cube in game form. For the deformed cube described in Section~\ref{sec:related} (with
$\varepsilon=1/3$, $\gamma=1/16$, $d=2,\dots,5$) the shadow has $2^d$ vertices and the parametric value
$\max[x_d+tx_{d-1}]$ has $2^{d-1}$ pieces. Written as a parametrised game by the same embedding, it gives a
$(2d+1)\times(d+1)$ game with $\ell=4,6,12,22$ (the penalty region adds pieces), and on the doubled game the
fewest pivots over all labels are $14$, $23$, $39$, $64$. So this classical example, too, can be used in
Theorem~\ref{thm:main}; the statement is for these sizes only.
(7) The relation between Murty's matrix and the game $(A,A\T)$ stated in Section~\ref{sec:related} (added in
version~1.1). For $p=2,3,4$ and $n\le7$: the cones met by the line $\pi-\gamma e$, the place of the rank-1
condition in each cone, and the symmetric equilibria, each checked directly in the game; this was computed by
two separately written programs. For $p=2$ and $n\le6$ (and, as a control, $p=3$, $n\le5$ and $p=4$, $n\le4$):
all Nash equilibria of $(A,A\T)$, by enumeration of the vertices of the best-response polytope; one program.
That program is \texttt{murty\_rank1\_check.py} in the verification package.

\section{Relation to earlier work, and what was not checked}\label{sec:related}

\emph{Games.} Savani and von Stengel \cite{SvS04,SvS,SvS03} prove exponential LH paths from every label for
games built from dual cyclic polytopes; these games are not zero-sum. Their conclusions state the zero-sum
question in the form recalled in the introduction. Von Stengel \cite{vS12} proves (his Theorem~1) that for
$p>2$ the game $(A,A\T)$ has rank $1$, is nondegenerate and has $2^n-1$ equilibria, and remarks that the path
of the parametrised linear program of Adsul et al.\ therefore has exponentially many segments; he adds that
Murty \cite{Murty} describes a parametrised linear program with a path of length $2^n$, whose matrix is $A$
with $p=1$, and that the payoffs of his game were inspired by Murty's example but are not systematically
constructed from it. The joint paper \cite{AGMSvS} reproduces the theorem (its Theorem~21). Neither paper
makes a statement about the LH algorithm on rank-1 or zero-sum games. Theobald \cite{Theobald} gives a
parametric simplex-type enumeration for rank-1 games.

\emph{Homotopy methods.} Balthasar \cite{Balthasar} analyses the relations between the LH algorithm, the
algorithm of van den Elzen and Talman and the global Newton method of Govindan and Wilson \cite{GW}. She
states (Section~3, with reference to Govindan and Wilson) that the global Newton method for the ray of games
$(A,B)\oplus\lambda\,(e_i,0)$, in which the unit vector $e_i$ is added to every column of the first player's
matrix, corresponds to the LH algorithm with missing label $i$; and she shows by an example (Section~2) that
the van den Elzen--Talman algorithm, started at a pure strategy and its best reply, in general finds a
different equilibrium than the corresponding LH path. In the zero-sum case the game of that ray is
$(M+\lambda e_k\one\T,-M)$, which has the same equilibria as the zero-sum game $M^{\lambda}$ of Section~3,
because the two differ in the second player's payoffs by a term that does not depend on her strategy. What
this note proves and uses is one direction only: by Lemma~\ref{lem:saddle}, every $k$-almost completely
labelled pair, normalised, is an equilibrium of a game on that ray. We do not use that $\lambda$ is monotone
along the LH path, we do not identify the LH path with the path of the global Newton method, and nothing here
concerns the van den Elzen--Talman algorithm. The paths counted in this note are LH paths in the sense of
Definition~\ref{def:seq} and Remark~\ref{rem:alg}. A homotopy description of LH is also used in \cite{GPS}.

\emph{Murty, and the relation of the game $(A,A\T)$ to his example.} Let $\tilde M(n)$ be the lower
triangular matrix with ones on the diagonal and twos below it, introduced in \cite{Murty78} and used in
\cite{Murty} and in Chapter~6 of \cite{MurtyBook}. Murty shows that the
line $\tilde q(n)-\gamma e$, with $\tilde q(n)=(2^n,\dots,2)$ and $e$ the vector of ones, crosses the interior
of every one of the $2^n$ complementary cones of $\tilde M(n)$ \cite[Theorem~6.1]{MurtyBook}, and deduces
$2^n$ pivots for the parametric complementarity algorithm, $2^n$ for Lemke's complementary pivot method with
the covering vector $e$, and $2^n-1$ for a principal pivoting method \cite[Theorems~6.2 to~6.4]{MurtyBook}.
In \cite{Murty} he shows that the parametric program $\min cz$, $w-\tilde M(n)z=\tilde q(n)-\lambda e$,
$w,z\ge0$, has exactly $2^n$ optimality intervals, with a unique optimal basis in the interior of each, and
notes that by duality the same holds for parametric costs. Murty's results concern one complementarity
problem, one line and one covering vector; they contain no statement on games, on the LH algorithm, on unit
covering vectors or on every starting label.

The game matrix of Section~\ref{sec:family} is related to $\tilde M(n)$ by $A\T=D\,\tilde M(n)\,D$ with
$D=\mathrm{diag}(p,\dots,p^{\,n})$. Von Stengel \cite{vS12} notes that Murty's linear program has the matrix
$A$ with $p=1$, and writes that the payoffs of his game ``have been inspired by Murty's example, but are not
systematically constructed from it''. The exact relation that we can state has two parts. Write
$\pi_i=p^{-i}$ and let $e$ be the vector of ones.

(a) One player. For a row strategy $x$ and $\xi=Dx$, column $c$ of the zero-sum game $A-t\one b\T$ pays
$p^{\,c}\bigl((\tilde M(n)\xi)_c-2t\bigr)$ against $x$. Hence $x$ has support $S$ and every column of $S$ is a
best reply to $x$, with payoff $-\alpha$, if and only if $\xi$ is a complementary solution with support $S$
of the problem $w=\tilde M(n)z+q$, $w,z\ge0$, $w\T z=0$ with $q=\alpha\pi-2te$, normalised by $\pi\T\xi=1$;
the solution is strictly complementary exactly when the best replies are exactly the columns of $S$. For
$\alpha>0$ only the direction $\pi-\gamma e$ of $q$ matters, with $\gamma=2t/\alpha$. For ratio $p=2$ this is
the direction of Murty's line, since $\tilde q(n)=2^{\,n+1}\pi$, and his theorem says that the line meets the
interior of all $2^n$ complementary cones (the cone of the empty set included, which corresponds to no
strategy).

(b) Both players. By the symmetry of the game and the parametrisation of rank-1 games in \cite{AGMSvS}, a
pair $(x,x)$ is an equilibrium of $(A,A\T)$ if and only if (a) holds with $t=a\T x$. Then $t=e\T\xi$ and
$\alpha=p^{\,s}\xi_s>0$ with $s=\max S$, and in terms of the solution $\xi_0=\xi/\alpha$ on the line the
condition reads $e\T\xi_0=\gamma/2$. This scalar condition is not part of Murty's problem. For ratio $p=2$ it
is met in the interior of a cone only for $S=\{1\}$. For every other nonempty $S$ it is met only at an
endpoint of the interval in which the line crosses the cone of $S$, on the common face of the cones of $S$ and
of $S$ with $s-1$ added or removed: if $s-1\in S$ its weight is zero, and if $s-1\notin S$ strategy $s-1$ is
a best reply outside the support (this follows from the payoff $p^{\,s-1}\xi_{s-1}+2\alpha/p$ of strategy
$s-1$). So the game $(A,A\T)$ with $p=2$ is degenerate (for $n=2$, both pure strategies pay $16$ against the
pure strategy $2$); in exact computation it has $2^{\,n-1}$ symmetric equilibria for $n\le7$, and no other
equilibria for $n\le6$. For $p=3$ and $p=4$ the condition
is met in the interior of every cone with nonempty $S$, which gives the $2^n-1$ equilibria of von Stengel's
theorem, and the line passes the cones in the same order as Murty's line.

Status of (a) and (b). The identities, the equivalences and the statement on $s-1$ are proved by the lines
above, for all $n$ and $p$. The statements on the cones met, on the place of the scalar condition, on the
number of symmetric equilibria and on the order are computed, in exact arithmetic, for $n\le7$ and
$p=2,3,4$; that the game with $p=2$ has no
equilibria other than the $2^{\,n-1}$ symmetric ones is computed for $n\le6$
(Section~\ref{sec:comp}, item~(7)). Murty's theorem on his line is quoted from his texts.

Conclusion. In this description Murty's example is the degenerate boundary case $p=2$ of von Stengel's
family, and the count $2^n-1$ needs $p>2$: it is von Stengel's result \cite{vS12}, and it is not a consequence
of Murty's theorems. Lemma~\ref{lem:a} is proved in Section~\ref{sec:family} directly and uses nothing from
Murty.

\emph{Parametric linear programming; one long label is generic.} After Theorem~\ref{thm:param} this is the
closest earlier work. Murty \cite{Murty} and
Goldfarb \cite{Goldfarb} gave exponential examples for parametric and shadow-vertex methods. Murty's are
described above. Goldfarb's example we know only through Amenta and
Ziegler \cite{AZ}, who re-derive it as a deformed product. In their form it is the program ``maximise $x_d$''
over the deformed cube $0\le x_1\le1$, $\varepsilon x_1\le x_2\le 1-\varepsilon x_1$,
$\varepsilon(x_j-\gamma x_{j-1})\le x_{j+1}\le 1-\varepsilon(x_j-\gamma x_{j-1})$, with
$0<4\gamma<\varepsilon<1/2$: a polytope of dimension $d$ with $2d$ facets whose projection to the last two
coordinates has all $2^d$ vertices on its boundary \cite[Theorem~4.4, credited to Goldfarb]{AZ}, so that the
shadow vertex rule visits every vertex for this one pair of objectives. They state that Murty \cite{Murty}
was the first to give such examples, in the framework of linear complementarity problems, and call
Goldfarb's essentially equivalent but more explicit \cite[Section~4.3]{AZ}. All their lower bounds,
including their new polytopes with one large shadow, concern a single projection; according to our reading,
the paper contains no statement on long paths for many objectives or starting vertices at once, and nothing
on Lemke's method or on games. One
exponentially long label
on a zero-sum game should not be regarded as new. It is asserted, without a construction or a reference,
in \cite[Section~5]{vS02} (the sentence quoted in the Introduction). By the following sketch it also follows from the classical
examples: given a linear program with an exponentially long
parametric-objective path, one can present the upper boundary of its polytope as a hypograph over a simplex
one of whose facets is a level set of the auxiliary objective, replacing vertical walls by steep ones; the
auxiliary objective then becomes a barycentric coordinate $x_k$, and Theorem~\ref{thm:param} gives a
zero-sum game on which label $k$ has an exponentially long path. We have not written out this embedding in
general; for Murty's own example it is carried out by exact computation in Section~\ref{sec:comp}, item~(5). A specialist may also regard Theorem~\ref{thm:param} itself as close to
known: the LH algorithm and Lemke's algorithm are closely related (a unified view of the two is given in
Chapter~4 of \cite{SavaniThesis}), and Lemke's algorithm applied to a linear program corresponds to the
self-dual parametric simplex method (conclusions of \cite{SvS}). We did not find the statement for a
missing label.

\emph{Black's theorem.} Black \cite{Black} proves (his Theorem~1.1): for each $n$ there are an
$n$-dimensional simple polytope with $3n$ facets, a vertex and an objective $c$ such that every shadow path
from that vertex towards the optimum of $c$ has length at least $2^n$, whatever auxiliary objective is
chosen. The comparison below rests on his Sections~1 to~3, which contain all statements and proofs on shadow
rules; his Section~4 concerns steepest-edge rules. In his language, our results concern, for each row label $k$, the one
parametric path on the polyhedron $D$ of Section~3 from the auxiliary objective $x_k$ to the objective $v$;
this path starts at the pure strategy $e_k$. Column labels give the same on the polyhedron of the other
player. Table~\ref{tab:black} compares the statements. Neither contains the other. His theorem controls the
auxiliary objectives in the normal cone of one starting vertex. The auxiliary objectives of the row labels
are the barycentric coordinates $x_1,\dots,x_m$; they sum to one, so their gradients sum to zero and cannot
all lie in one pointed cone: at least one row label is outside. (A positive answer to his Open Problem~3.7,
whether every shadow of some family of polytopes is exponential, would cover all row labels. The later
theorem of Black and Xue \cite{BX}, discussed below, fixes the objective instead of the starting vertex, and
this already covers all row labels.) A
column label is not a shadow path of the row player's polyhedron at all: the subsidy on column $j$ shifts
one constraint of $D$. Conversely, our theorems control one auxiliary objective at each pure strategy and
say nothing about other auxiliary objectives.

\begin{table}[ht]
\centering\small\hyphenpenalty=10000\exhyphenpenalty=10000
\begin{tabular}{p{3.6cm}p{5.4cm}p{5.4cm}}
\toprule
 & Black \cite{Black}, Theorem 1.1 & Corollary~\ref{cor:family}\\
\midrule
polyhedron & dimension $n$, $3n$ facets, obtained by cutting a deformed cube; not explicit &
 the two players' polyhedra for the explicit game $Q_n$: dimension $2n$, $4n$ facets each\\
starting vertices covered & one & all $2n$ pure strategies of each player\\
auxiliary objectives covered at a starting vertex & all & one, the coordinate of that pure strategy\\
length & at least $2^n$ & at least $2^{n}-3$\\
size of the numbers & not controlled (his remark after Theorem~3.3) & integers of $O(n)$ bits\\
game form, LH algorithm & not considered & yes\\
\bottomrule
\end{tabular}
\caption{The theorem of Black on shadow paths and the explicit family of this note.}\label{tab:black}
\end{table}

\emph{Black and Xue.} Black and Xue \cite{BX} prove (their Theorem~3.14 and the remark after it) that for each $d\ge3$ there is a
$(d+1)$-dimensional polyhedron $P$ with $(2d+1)(d+1)$ facets, all of whose outer facet normals have positive
last coordinate, such that for every nonzero $c\in\R^d$ the ray $\{(\lambda c,1):\lambda\ge0\}$ meets the
interiors of the normal cones of at least $2^{d-1}$ vertices of $P$. With one more facet $P$ becomes a
polytope (their Corollary~3.15), and they deduce that every coherent monotone path for the objective
$e_{d+1}$ has length at least $2^{d-1}-1$ (Theorem~1.1), that so has the shadow path from $w=e_{d+1}$ towards
every $c$ orthogonal to $w$ (Corollary~1.3), and that the parametric program with objective $w+\lambda c$
has at least $2^{d-1}$ optimal solutions for every $c$ linearly independent of $w$ (Corollary~1.5). The
polyhedron is obtained from the classical one-projection examples by linear maps and successive cuts,
with constants chosen sufficiently small or large; no coordinates and no bound on the size of the numbers
are stated, and games are not considered. Through Theorem~\ref{thm:param} their result bears on the row
labels. Since all outer normals point upward, $P=\{(u,z):z\le\min_jf_j(u)\}$ for affine functions
$f_1,\dots,f_{n'}$ on $\R^d$, $n'=(2d+1)(d+1)$. Take a $d$-simplex with vertices $q_1,\dots,q_{d+1}$ whose
interior contains the projections of all vertices of $P$, and the zero-sum game with
$M_{ij}=f_j(q_i)$. Its polyhedron $D$ of Section~3 is the image of the part of $P$ over the simplex under the
affine map that takes $u$ to its barycentric coordinates; every vertex of $P$ is mapped to a vertex of $D$
at which the same constraints are tight, so the two normal cones correspond, and the objective $v+\lambda x_k$ corresponds, up to a constant, to $(\lambda g_k,1)$, where
$g_k\ne0$ is the gradient of the $k$-th barycentric coordinate. Each such vertex is the unique maximiser
over $D$ on an open interval of $\lambda$, and different vertices give different pieces. So $V_k$ has at least $2^{d-1}$ pieces, and
Theorem~\ref{thm:param} gives at least $2^{d-1}-2$ pivots for every row label of this
$(d+1)\times(2d+1)(d+1)$ game. The argument says nothing about the column labels: a subsidy on a column
shifts a constraint of $D$ and is not a direction of objectives on it. So their theorem, read in this way,
gives long paths from all labels of one player, on games that are not square and whose entries are not
controlled, with bound $2^{\sqrt{N/2}-2}-2$ in the total number $N=2(d+1)^2$ of pure strategies (that is, $2^{m-2}-2$ in
the number $m=d+1$ of rows), and it
covers every direction $c$, not only the coordinate directions. Corollary~\ref{cor:family} gives long
paths from all $4n$ labels of both players on explicit square games with integer entries of $O(n)$ bits,
with bound $2^{N/4}-3$ for $N=4n$, and Theorem~\ref{thm:main} applies to any parametrised zero-sum game.

\emph{Size of the numbers.} Neither \cite{Black} nor \cite{BX} bounds the size of the numbers. For a
statement of the type of \cite[Theorem~1.1]{Black}, A.~E.~Black (personal communication, 14 December 2026)
has described a polytope of polynomial bit size. Start from the dual of Murty's parametric program
\cite{Murty}, for which the parametric program between the objectives $(1,\dots,1)$ and
$(1,2,\dots,2^{n-1})$ has exponentially many optima; the argument extends to $(1,\dots,1)$ and every
objective $r$ with $r_1>0$ and $2r_i\le r_{i+1}$ for $1\le i<n$. These objectives form a cone. Intersect the
polytope with a translate, of polynomial bit size, of the polar of that cone, placed so that it cuts off only the optimum
for $(1,2,\dots,2^{n-1})$. The resulting polytope has polynomial size and a vertex at which the objectives
that are optimised are exactly those with $r_1\ge0$ and $2r_i\le r_{i+1}$, so every shadow path from that
vertex to the maximum of $(1,\dots,1)$ is exponentially long. We report the example as he described it and
have not written out the details. It concerns the size of the numbers in a statement about one starting
vertex. For the games of this note, Corollary~\ref{cor:family} bounds the bit length of each entry by $O(n)$; whether
polynomially bounded entries suffice remains open.

\emph{Novelty.} We did not find Theorem~\ref{thm:main} or Corollary~\ref{cor:family} in the
literature: not in the papers of Savani and von Stengel \cite{SvS,SvS03,SvS04}, in Savani's thesis
\cite{SavaniThesis}, in the surveys \cite{vS02,vS07,vS21}, or in the papers on rank-1 games
\cite{vS12,AGMSvS,Theobald}. The closest statement on zero-sum games is the sentence of
\cite{vS02} quoted in the Introduction, which the versions of this note before~1.3 did not cite. It is quoted from the author's
preprint of the chapter, page~33, in which it is the only statement on the running time of the LH
algorithm on zero-sum games. The paper \cite{vS12} has no statement on the LH
algorithm on zero-sum games; version~1 credited its Theorem~1 to
\cite{AGMSvS} and to Murty, which is the error of attribution corrected in version~1.1. For \cite{AGMSvS}
we refer to version~4 of the arXiv text. The statement of \cite{GW} about the ray of games is taken from
\cite{Balthasar}, and the results of \cite{Murty78} are quoted as reproduced in Chapter~6 of
\cite{MurtyBook}. We know \cite{BirgeGana} only through \cite{MurtyBook}, which cites it for the variable
dimension algorithm on the transposed matrix, and \cite{GassSaaty} only through \cite{Black}. The statement for every label
would already be known if a classical paper contained a matrix game whose parametric paths are exponentially
long in all unit directions of the two players, or a statement on Lemke's method with every unit covering
vector on a matrix game. Murty's two texts \cite{Murty,MurtyBook} contain neither: one line, one covering
vector, no games. The recent paper \cite{BX} contains no game either; read as above, its polyhedra give long
paths from all labels of one player, and nothing about those of the other.
Goldfarb's papers \cite{Goldfarb} we know only through the descriptions in \cite{AZ,SvS,Black}, which speak
of a single projection
or a single path. Consequently the claim of
novelty for the doubling rests on this: the content of Murty's texts, the remark of Savani and von Stengel that the
examples of Murty and Goldfarb do not give long LH paths from every label, and our not having found an
earlier statement. The sentence of \cite{vS02} quoted in
the Introduction gives no construction and does not mention the missing label; if it is read as a statement
about every missing label, then what this note adds is a construction and a proof, not the assertion.
That we did not find the statements
does not establish novelty; they may be known to specialists and unwritten.

Open questions. (1) Zero-sum games with polynomially bounded integer entries. (2) Is $Q_n$ nondegenerate for
all $n$, and are the path lengths exactly those of Section~\ref{sec:comp}? (3) Is the number of pivots on a
nondegenerate zero-sum game always about twice the number of pieces? (4) Expected path length for a random
starting label on other zero-sum families, and smoothed analysis; the present construction, like that of
\cite{SvS}, uses payoffs of very different magnitudes.

\paragraph{Acknowledgement.} The author thanks Bernhard von Stengel for comments on version~1, which led to
the corrected attribution of Lemma~\ref{lem:a} and to the reference to Balthasar's paper. The author also thanks
Alexander Black for the example on the size of the numbers reported in Section~\ref{sec:related}.

\section{How this work was carried out}\label{sec:ai}

The work in this paper was carried out by the author with the use of the AI system Claude (Anthropic) and his own tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage,
decided which results to pursue and set the standards of verification: a claim was kept only after it had
been checked a second time and confirmed by exact computation. Under that direction
the AI system was used to derive and check proofs, to write the programs, to run the computations and to
draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to separate AI-assisted checks of the arguments, with corrections where needed. The
author is responsible for the content and for any errors. The results have not yet been peer reviewed.

Status of the claims. Theorem~\ref{thm:param} and the explicit family in its first form (with the bound
$2^{\,n-1}-2$) were checked step by step three times with AI assistance: by a second derivation, by a check
of the four points of Section~6, and by a check of the whole manuscript. The doubling theorem in its general
form was found in the last of these checks and was then checked line by line a second time. The first statement of
Lemma~\ref{lem:a} is von Stengel's theorem
\cite{vS12}; the proof given here (the uniqueness statement and its use in Corollary~\ref{cor:family} for the bound $2^n-3$) was
written out from a sketch and then checked line by line once more.
The results were confirmed by exact computation on the ranges stated in Section~\ref{sec:comp}; the
path-length table was computed by three programs written independently of one another, without shared code.
The statements on the relation to Murty's example added in version~1.1 (Section~\ref{sec:related}) were
derived and computed twice, by separately written programs, on the ranges stated there; that the game with
$p=2$ has no further equilibria rests on one program.
The results are not machine-checked in a proof assistant. Novelty: we did not find the statements in the literature
(Section~\ref{sec:related}).

\end{document}